\documentclass[11pt]{article}
\ifdefined\pdfgentounicode
  \input{glyphtounicode}
\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,fullpage,microtype}
\usepackage{amsmath,amssymb,amsthm,thm-restate}
\usepackage{booktabs,tabularx,xcolor,tikz}
\definecolor{ink}{RGB}{18,59,115}
\usepackage[colorlinks=true,allcolors=ink]{hyperref}
\usepackage[capitalize,nameinlink,noabbrev]{cleveref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newcommand{\boxproblem}[3]{%
  \begin{center}\fbox{\begin{minipage}{.96\linewidth}
  \smallskip\textsc{#1}\par\smallskip
  \begin{tabularx}{\linewidth}{@{}lX@{}}\textbf{Input}& #2\\
  \textbf{Task}& #3\end{tabularx}\smallskip
  \end{minipage}}\end{center}}
\newcommand{\circum}{\operatorname{circ}}
\newcommand{\cl}{\operatorname{cl}}
\newcommand{\A}{A_*}
\newcommand{\base}{B_0}
\newcommand{\bits}{\ell}
\newcommand{\free}{\ast}
\title{A polynomial Turing kernel for undirected \texorpdfstring{$k$}{k}-Path}
\author{Tomohiro Koana\thanks{Graduate School of Information Science and Technology, The University of Tokyo, Japan.\newline Email: \texttt{tomohiro.koana@gmail.com}.}
\and Soh Kumabe\thanks{CyberAgent, Inc., Tokyo, Japan. Email: \texttt{kumabe\_soh@cyberagent.co.jp}.}}
\date{}
\hypersetup{pdfauthor={Tomohiro Koana and Soh Kumabe},
pdftitle={A polynomial Turing kernel for undirected k-Path}}
\begin{document}
\maketitle

\begin{abstract}
We give a deterministic polynomial Turing kernel for undirected $k$-Path on general graphs.
Each query asks for a simple path with free endpoints in an undirected graph on $O(k^{800})$ vertices.
\end{abstract}

\noindent\textbf{AI use.}
ChatGPT Pro generated the original proof of Theorem~\ref{thm:main}.
Codex (GPT-6) simplified the proof and wrote this manuscript.

\section{Introduction}

We consider the following problem parameterized by $k$.

\boxproblem{$k$-Path}
{A finite simple undirected graph $G$ and a nonnegative integer $k$.}
{Is there a simple path on $k$ vertices in $G$?}

Both endpoints are free.
Consequently, we can equivalently ask for a path on at least $k$ vertices.
We take the answer at $k=0$ to be yes.

A polynomial Turing kernel decides an instance in polynomial time with access to an oracle for instances of size polynomial in the parameter.
It may choose its queries adaptively.
Lokshtanov~\cite[Chapter~10]{lok} asked whether such a kernel exists for paths in planar graphs.
Jansen~\cite{jansen} gave such kernels for planar graphs, graphs of bounded degree, claw-free graphs and graphs excluding $K_{3,t}$ as a minor for fixed $t\ge3$.
Jansen, Pilipczuk and Wrochna~\cite{jpw} obtained a polynomial Turing kernel on every class excluding a fixed topological minor.
Counting edges instead of vertices changes the path parameter by one.
We answer the unrestricted question stated by Jansen~\cite[Problem~6]{survey}.

\begin{restatable}{theorem}{mainresult}\label{thm:main}
Undirected $k$-Path admits a deterministic polynomial Turing kernel.
On an explicitly represented graph with $k$ given in binary, the algorithm takes polynomial bit time, charging for writing the queries and one step per answer.
Each query is an ordinary undirected $k'$-Path instance on $O(k^{800})$ vertices with an encoding of $O(k^{1600})$ bits.
\end{restatable}

The exponent in \cref{thm:main} is a conservative bound.
Our goal is to show that a polynomial suffices.
The distinction between one instance and many matters here.
A single polynomial kernel would imply $\mathrm{NP}\subseteq\mathrm{coNP}/\mathrm{poly}$ by the disjoint-union argument of Bodlaender et al.~\cite{bdfh} and the compression lower bound of Fortnow and Santhanam~\cite{fs}.

\subsection{Proof idea}

Depth-first search either finds the desired path or gives a tree in which every subtree has fewer than $k$ ancestors.
We process the tree from the leaves up.
For each subtree we keep an induced subgraph that preserves the maximum order of a path even if the graph above the subtree is replaced arbitrarily.
The replacement graph can meet the subtree only through the ancestors.

Why is it difficult to reduce one subtree?
A longest path can enter it many times.
Keeping a longest path between each pair of ancestors separately can destroy the disjointness of the pieces needed together.
We can afford to store all combinations of a constant number of visits.
The main issue is what to do when the number of visits is large.

We use a hierarchy of connected vertex sets.
In a 3-connected graph, removing a longest cycle reduces the maximum cycle length by a constant factor.
Additional small separators control how many of the resulting sets a path can visit.
This still leaves the possibility of making many choices at each of logarithmically many levels.

The key observation concerns two visits to a connected set.
We can join their initial ends to one another and their final ends to one another, reversing the part of the path in between.
If two unused sets would allow this change with a gain in length, the visits cannot occur together.
We use this observation to describe a chain of sets with many visits in $O(\log k)$ bits.
The description occasionally skips several levels at once.
Whenever it cannot skip farther, it gives us unused alternatives for use in later exchanges.
Enumerating the descriptions leaves polynomially many sets to handle explicitly.
For the remaining sets we can use tables for a constant number of visits.

\section{Replacing part of a graph}\label{sec:local}

The \emph{order} of a path is its number of vertices and its \emph{length} is its number of edges.
The circumference $\circum(H)$ is the maximum length of a cycle of $H$.
Empty maxima are zero and all logarithms are binary.
We assume $k\ge5$ throughout the proof, as smaller instances can be decided by enumeration.

The local input consists of a graph on a set $\A$ of \emph{private} vertices and its edges to a disjoint set $\base$ of at most $k$ vertices called \emph{labels}.
An \emph{exterior} is any finite simple undirected graph containing $\base$ and disjoint from $\A$.
We take the union with this graph, using only the specified edges between $\A$ and the exterior.
A summary keeps an induced subset of $\A$ and the corresponding edges to $\base$.

\begin{restatable}{lemma}{summarylemma}\label{lem:summary}
Suppose the graph on $\A$ has no path of order $k$ and put $s=|\A|$.
There is a summary on $O(k^{794})$ vertices preserving the maximum path order for every exterior.
We can find it deterministically in time polynomial in $s+k$, using ordinary undirected path queries on $O((s+k)k\log(s+k))$ vertices.
\end{restatable}

We first give the local operations, including the implementation of the queries.
We prove \cref{lem:summary} in \cref{sec:finish} and explain how to keep $s$ small in \cref{sec:global}.

\subsection{One optimum for all deletions}

If $\A$ is empty, return it unchanged.
Otherwise order $\A$ once and for all.
For the proof, fix any exterior and choose a path $P$ of maximum order, breaking ties by maximizing its incidence vector on $\A$ lexicographically.
Orient $P$ arbitrarily.
All choices made by the algorithm will be independent of the exterior.
Removing $\base$ cuts $P$ into at most $k+1$ pieces, each private piece having at most $k-1$ vertices.
Hence
\[
  |V(P)\cap\A|\le M=(k+1)(k-1).
\]

For $A\subseteq\A$ a \emph{run} in $A$ is a nonempty maximal interval of $P$ in $A$.
Its type is the ordered pair of its immediate neighbors on $P$, using $\free$ for a missing neighbor at either end.
We call the present neighbors \emph{contacts}.
A realization of a type is a nonempty path inside $A$ with the required adjacencies at the two ends.
The symbol $\free$ imposes no adjacency.
We allow a single vertex.
For a list of types the realizing paths must be vertex-disjoint in $A$.
Contacts lie outside $A$ and can recur in different types.

Compare realizations first by total order inside $A$ and then by the incidence vector of their union on $\A$.
We use this order for all regions of the same local input.
A list of all runs of $P$ in $A$ can be replaced by any realization of the same types, keeping each occurrence of an outside vertex in place.
Thus every best realization of this list uses exactly $V(P)\cap A$.
For a single run, a better realization disjoint from the rest of $P$ is likewise impossible.
We may reverse a realizing path when we reverse its type.

\begin{lemma}\label{lem:rank}
Let $\mathcal A$ be a disjoint family of private sets and let $D$ be a set of $h$ possible contacts outside their union.
For each list of one to $a$ types over $D\cup\{\free\}$, rank the feasible members of $\mathcal A$ by their best realizations, best first.
Keep the first $M+1$ members of each ranking, or all if fewer.
\begin{enumerate}
\item If $p$ members of $\mathcal A$ meet $P$, a member containing a run with contacts in $D$ ranks among the first $p$ for the type of that run.
\item If a member has at most $a$ runs and all their contacts lie in $D$, the stored best realizations cover its intersection with $P$.
\end{enumerate}
For constant $a$ the union of the stored realizations has order $O(k^3(h+1)^{2a})$, or $O(k(h+1)^{2a})$ for a single member.
\end{lemma}
\begin{proof}
In either comparison any higher-ranked unused member allows a strict improvement by substitution.
Realizations in different members use different nonempty vertex sets, so there are no ties between members.
For the full list, apply the preceding observation about best realizations.
There are at most $a(h+1)^{2a}$ lists and each realization uses at most $a(k-1)$ vertices.
\end{proof}

For a specified type we can always exclude from consideration all members containing a present contact, then use \cref{lem:rank} on the remaining family.

\begin{lemma}\label{lem:mark}
If $A$ has at most $h$ possible outside neighbors, we can mark $O(k^3(h+1)^2)$ vertices of $A$ meeting every run in $A$.
\end{lemma}
\begin{proof}
For each type independently choose a best realization, exclude its vertices, and repeat until we have $M+1$ choices or none is feasible.
Mark all chosen vertices.
An unmarked run stays feasible throughout.
Every choice for its type would then be strictly better, and some choice would miss all private vertices of $P$.
This contradicts optimality.
\end{proof}

\subsection{Implementing the local tests}\label{sec:tests}

The next lemma also applies to the auxiliary graphs used later.
Every path in each such graph will lift to a path of at least the same order in the private graph.

\begin{lemma}\label{lem:queries}
In a graph on at most $s$ vertices without a path of order $k$, we can find
\begin{enumerate}
\item a best realization of any list of at most twelve types, or
\item a longest cycle, optionally required to contain two specified vertices.
\end{enumerate}
We can restrict the allowed vertices in advance and report infeasibility.
The time and query bounds of \cref{lem:summary} suffice.
\end{lemma}
\begin{proof}
All edges of an undirected depth-first search join comparable vertices in the search forest.
Indeed, an edge to an unvisited vertex triggers its exploration before the current call returns.
Thus two separate child subtrees have no edge between them.
Each root-to-leaf path has fewer than $k$ vertices, so the graph has at most $sk$ edges.

\paragraph{A small circuit.}
Guess a positive order $m_j\le s$ for each requested path, with sum at most $s$.
Give each vertex either the symbol unused or one position $(j,i)$ with $1\le i\le m_j$.
Check the following requirements.
\begin{itemize}
\item Each $(j,1)$ occurs and exactly $\sum_j m_j$ vertices are used.
\item Every vertex at $(j,i)$ with $i<m_j$ has a neighbor at $(j,i+1)$.
\item The first and last positions satisfy the prescribed adjacencies.
\end{itemize}
Induction gives at least one vertex in every position.
The total count forces exactly one.
For a cycle use one list of positions with $m_1\ge3$, require adjacency from the last to the first, and require the specified vertices to be used.

A Boolean circuit of fan-in two uses $O((s+k)k\log(s+k))$ gates for these checks.
For each directed incidence it compares two positions and tests succession in $O(\log(s+k))$ gates.
For each vertex it takes the disjunction over its neighbors.
Range checks, additions, and comparisons of the total to a threshold need only $O(\log(s+k))$ gates per vertex, using ordinary binary addition with carries.
The adjacency tests for contacts use fixed bits of the input.
The same bound allows restrictions on the bits of the assignment and on the incidence vector.
Testing orders and then fixing the vector one bit at a time with preference for one finds the optimum.
Fix the remaining bits by feasibility tests to obtain witnesses.
All these procedures take polynomially many decisions.

\paragraph{Conversion to ordinary path queries.}
We detail the size of the reductions through vertex cover and Hamiltonian cycle, following the classical reductions of Karp~\cite{karp}.
Introduce one variable per gate, forbid every inconsistent tuple of inputs and output by a clause, and require acceptance.
This gives a CNF formula with linearly many literal occurrences in the circuit size.
Make an edge between the two literals of every variable and a clique on the occurrences in every clause.
Join each occurrence to its literal.
With $v$ variables, a cover of size
\[
 q=v+\sum_{\text{clauses }D}(|D|-1)
\]
must choose exactly one literal per variable and omit exactly one occurrence per clause.
The omitted occurrences have their literals chosen.
Thus setting the chosen literals true gives a satisfying assignment, and conversely any satisfying assignment gives a cover.
The cover graph has linearly many edges since clauses have bounded size.
Handle empty clauses and trivial instances directly.

Delete isolates.
Assume $1\le q$ is smaller than the order of the remaining graph, which has $e$ edges.
Construct a directed graph with $q$ vertices called slots.
For each edge $uv$ introduce four vertices $u_0,u_1,v_0,v_1$ specific to this edge and the arcs
\[
 u_0\to u_1,\qquad v_0\to v_1,\qquad
 u_0\leftrightarrow v_0,\qquad u_1\leftrightarrow v_1.
\]
Order the incidences at each vertex $u$ arbitrarily.
Link $u_1$ at each incidence to $u_0$ at the next by an arc.
Add arcs from every slot to the first $u_0$ of each vertex and from the last $u_1$ to every slot.

In a directed spanning cycle each gadget uses either the two straight arcs or a traversal of all four vertices from one side.
For instance, $u_0\to v_0$ forces $v_0\to v_1$ to avoid a proper two-cycle and then $v_1\to u_1$ to supply the predecessor of $u_1$.
If neither cross arc at position zero is taken, both straight arcs are forced.
Thus the slots start $q$ complete chains of distinct vertices, at least one at each edge.
Conversely, enlarge a cover to size $q$, arrange its chains cyclically between the slots and take the four-vertex traversal at each singly covered edge.

Replace every directed vertex by an undirected three-vertex path with an input, middle and output vertex.
Replace arcs by edges from outputs to inputs.
The middle vertices have degree two, so a spanning cycle traverses all paths consistently after choosing its orientation.
Duplicate one middle vertex with the same two neighbors and attach one new leaf to each copy.
A spanning cycle opens there into a spanning path between the leaves.
Conversely the leaves force the ends of any spanning path, and the two copies use different original neighbors since the path spans the rest of the graph.
Removing the leaves and identifying the copies closes the cycle.
This is a simple undirected graph of order $3(q+4e)+3$, linear in the circuit size.
We ask for a path of precisely that order.
\end{proof}

\section{Two structural bounds}\label{sec:structure}

We use elementary decompositions and two bounds for 3-connected graphs.
The first compares the length of a path with the circumference.
The second bounds the number of vertices we must delete to separate large cycles from a longest cycle.

\subsection{Separating at one or two vertices}\label{sec:split}

A tree decomposition covers the vertices and edges by bags indexed by a tree, with the bags containing any given vertex inducing a connected subtree.
The \emph{adhesion} of a tree edge is the intersection of its bags.
The \emph{torso} of a bag adds all edges within each incident adhesion to the graph induced by the bag.
We root each tree and call the adhesion to the parent the \emph{incoming adhesion}, empty at the root.
A node introduces its bag minus this adhesion.
Its \emph{interior} consists of all vertices introduced in its subtree.
The only possible neighbors of the interior outside it are in the incoming adhesion.
Incomparable nodes have disjoint anticomplete interiors, by connectedness of occurrences.

\begin{lemma}\label{lem:split}
Each connected graph has a polynomial-time constructible tree decomposition of linear total bag order with the following properties.
\begin{enumerate}
\item Adhesions have order at most two.
Every torso is a singleton, an edge, a triangle or a 3-connected graph on at least four vertices.
\item In any one torso all added edges can be replaced simultaneously by paths of the original graph with disjoint interiors outside the bag.
\item Within a 2-connected block the decomposition alternates between terminal bags and separating pairs.
Successive pair nodes on a route have distinct pairs.
On each side of each pair adhesion, the part of the block on that side including the pair, with the pair edge restored, is 2-connected.
\end{enumerate}
\end{lemma}
\begin{proof}
Split at a cut vertex into the components after deletion with the vertex restored to each.
Join their decompositions at bags containing the cut vertex through a singleton bag for it.
This gives the usual decomposition into blocks, including bridges, with a singleton for an isolated vertex.
The restored sides are connected after removing the shared vertex, so a route through any block uses distinct cut vertices at its two ends.

Within a 2-connected block split at a separating pair $x,y$ into its components with both vertices and the edge $xy$ restored.
Each component sees both vertices.
Each restored part is 2-connected, since a path after one deletion can be shortened through $xy$ whenever it leaves the part.
If one pole is deleted, every excursion returns to the other pole.
Recurse and connect the decompositions through a central pair bag, attaching at terminal bags containing $xy$.
Such bags exist because the edge is retained in at least one part of every subsequent split.
The pair $x,y$ no longer separates a restored part.
It cannot become separating later in a part retaining both vertices, by shortening paths avoiding $x,y$ through the subsequent split edges.
Terminal parts are triangles or 3-connected graphs.
Attach the cut vertex bags at terminal bags containing the required vertex.

We refer to the two vertices in a separating pair as its \emph{poles}.
An adhesion of size two separates the original block into sides each containing a vertex beyond the pair.
The same path-shortening argument proves the last assertion.
Each side supplies a path between the poles with its interior on that side, since the restored edge lies on a cycle there.
For each added edge of a terminal bag choose such a path in the branch corresponding to its pair.
Different pairs use different branches.
For a central pair bag either side suffices.
This proves the second assertion, also for a family of vertex-disjoint cycles in a torso.

For a split of a part of order $r$ into parts of orders $r_j$ we have $\sum_j(r_j-2)=r-2$ for a pair and $\sum_j(r_j-1)=r-1$ for a cut vertex.
Each split has at least two children.
Applying the identities first to the blocks and then within each block gives linear total order, including the central bags.
Testing all vertices and pairs for separation takes polynomial time.
\end{proof}

\paragraph{Disjoint paths.}
We recall the flow argument we will use.
Split each vertex into an input and an output joined by a unit arc, direct adjacencies both ways from outputs to inputs, and connect the source to the first set and the second set to the sink.
Give all arcs except split arcs capacity greater than the graph order.
Unit augmentations give an integral maximum flow in polynomial time.
Indeed, when no residual source--sink path exists the reachable cut is saturated forward and carries no flow backward.
Removing flow cycles gives vertex-disjoint paths, including trivial paths in the intersection, and the cut gives a separating vertex set of the same size.
For paths with a common end exempt it from the unit bound.
Between two fixed distinct ends use unit capacity on a possible direct edge.
In a 3-connected graph even adjacent ends have three internally disjoint paths, since deleting their edge leaves two such paths.
Otherwise that edge would be a bridge after deleting at most one other vertex, in a graph that is still 2-connected.

\subsection{Paths in a 3-connected graph}\label{sec:vine}

Bondy and Locke~\cite{bl} proved a stronger bound on path length in terms of circumference.
We include a counting proof of the estimate we use.

\begin{lemma}\label{lem:vine}
Every path in a 3-connected graph of circumference $c$ has length at most $7c/2$.
\end{lemma}
\begin{proof}
Let $Q$ be a path from $s$ to $t$ of length at least two.
Use the split network with unsplit ends, unit adjacency arcs and no arcs into $s$ or out of $t$.
Send one unit along $Q$.
Subtracting this flow from a flow of value three gives two arc-disjoint residual paths after removing cycles.

Record the excursions of these paths from $Q$ back to $Q$ that jump strictly forward, including chords.
Call these paths \emph{bypasses}.
Their interiors are disjoint and outside $Q$, by the split capacities.
No two bypasses start at the same vertex except possibly at $s$.
Indeed, the only residual arc entering the output of an internal vertex of $Q$ reverses the next path edge.
Likewise their ends are distinct except at $t$.
Every internal position of $Q$ lies strictly between the ends of at least two bypasses.
For each residual path, consider the first time it passes that position.
At its input the only possible move is backward, and its output can only be entered from a later position.
Thus the residual path must jump over it.

Take an inclusion-minimal family covering every internal position strictly at least twice.
Exactly two bypasses start at $s$ and exactly two end at $t$, by minimality and the positions next to the ends.
Sweep the internal endpoints from left to right, processing ends before starts at a tie.
Partition the events into shortest nonempty blocks returning to two open bypasses.
The count never falls below two.
A bypass cannot start and end in one block, since every position it strictly covers would then be covered at least three times.
Hence only the two bypasses open at entry can end in a block.
There are two possibilities.
\begin{itemize}
\item A bypass $N$ starts at $a$ and an old bypass $A$ ends at $b>a$.
The other old bypass $B$ continues.
\item Bypasses $N,M$ start at $a,b$ and the old bypasses $A,B$ end at $d,e$, respectively, with $a<b<d<e$.
\end{itemize}

We construct seven cycles, each consisting of two internally disjoint strands from $s$ to $t$.
Between blocks, three pairs of strands use $Q,A$, three use $Q,B$, and one uses $A,B$, where $A,B$ denote the two currently open bypasses.
Start this way at $s$.
The following table gives all transitions.
An arrow from an incoming strand to an outgoing one follows $Q$ between the indicated end and start, possibly backwards.
A continuing strand simply stays on its path.

\begin{center}
\begin{tabular}{@{}cllc@{}}
\toprule
Events & First strand & Second strand & Multiplicity\\
\midrule
Two & $Q\to N$ at $a$ & $A\to Q$ at $b$ & 3\\
    & $Q\to Q$ & $B\to B$ & 2\\
    & $Q\to N$ at $a$ & $B\to B$ & 1\\
    & $A\to Q$ at $b$ & $B\to B$ & 1\\
\midrule
Four & $Q\to M$ at $b$ & $A\to Q$ at $d$ & 2\\
     & $Q\to N$ at $a$ & $A\to M$ from $d$ back to $b$ & 1\\
     & $Q\to N$ at $a$ & $B\to Q$ at $e$ & 3\\
     & $A\to M$ from $d$ back to $b$ & $B\to Q$ at $e$ & 1\\
\bottomrule
\end{tabular}
\end{center}

Each block restores the required multiplicities.
Within each row the two parts on $Q$ are disjoint.
When the last vertex of one block is the first of the next, a pair leaving on two bypasses has avoided that vertex.
Otherwise only the strand on $Q$ uses it and can continue from it.
Thus no internal vertex is repeated within a traversal.
Ending at $t$ gives seven simple cycles, also when there are no blocks.

Each edge of $Q$ between blocks occurs six times.
In a two-event block $Q[a,b]$ is used twice.
In a four-event block each of $Q[a,b]$, $Q[b,d]$ and $Q[d,e]$ is used twice.
Consequently $2|E(Q)|\le 7c$.
\end{proof}

\subsection{Separating long cycles}\label{sec:cut}

Fix a 3-connected graph $H$ and a longest cycle $C$ of length $c$.
We identify cycles with their vertex sets when taking intersections or deletions.
Every cycle $D$ disjoint from $C$ has length at most $2c/3$.
Indeed, take three disjoint paths between the cycles with interiors outside them.
Two ends on $C$ bound an arc of length at most $c/3$.
Replacing the arc by the corresponding paths and the longer arc of $D$ cannot lengthen $C$.

For $Q\subseteq V(H)$ let $\rho(Q)$ be the maximum number of vertex-disjoint paths from $Q$ to $C$.
For $W\subseteq V(H)$ write
\[
 \partial W=\{v\in W\mid v\in C\text{ or }N_H(v)\not\subseteq W\},
 \qquad b(W)=|\partial W|.
\]
Then $\rho(Q)=\min_{W\supseteq Q}b(W)$.
Every such boundary separates $Q$ from $C$.
Conversely, take a minimum separating set together with the components of its complement meeting $Q$ to obtain a suitable $W$.

The function $b$ is submodular.
It is $|W|$ minus the sum over $v\notin C$ of the indicators that $N_H[v]\subseteq W$, each of which is supermodular.
Intersecting and uniting minimizers proves submodularity of $\rho$.
Adding one vertex raises $\rho$ by at most one.
Let $\cl(Q)$ be the union of all minimizing supersets of $Q$.
It too minimizes $b$, by submodularity.
Equivalently it consists of the vertices whose addition leaves $\rho(Q)$ unchanged.
This description shows both that closure is monotone and that we can compute it by flow tests.

\begin{lemma}\label{lem:expand}
Given $Q$ of rank $r=\rho(Q)$, one can find $S$ of size at most $2r$ such that no set $D$ with $\rho(Q\cup D)\le r+1$ has two disjoint paths to $C$ in $H-S$.
\end{lemma}
\begin{proof}
Put $L=\cl(Q)$.
For each $v\in\partial L\setminus C$ choose one neighbor outside $L$.
Collect these neighbors in $E$, put $L'=\cl(Q\cup E)$ and take $S=\partial L'$.
Then $L\subseteq L'$ and $|S|\le r+|E|\le 2r$.

Suppose there are two such paths.
Both avoid $L'$, since its boundary contains all its cycle vertices and separates its remaining vertices from the outside.
Choose $W\supseteq Q\cup D$ with $b(W)\le r+1$.
Each path hits $\partial W$, so $|\partial W\cap L'|\le r-1$.
For either $U=L$ or $U=L'$ we have $b(W\cap U)\ge r$ as $Q\subseteq W\cap U$.
There is therefore a vertex of $\partial(W\cap U)$ outside $\partial W$.
It is outside $C$, has all neighbors in $W$ and has a neighbor outside $U$.

For $U=L$ this gives a chosen neighbor $x\in E\cap W$ outside $L$.
For $U=L'$ it gives $y\in W$ outside $L'$.
The first addition raises $\rho(Q)$, and the second raises $\rho(Q\cup\{x\})$, since $\cl(Q\cup\{x\})\subseteq L'$.
This contradicts $b(W)\le r+1$.
\end{proof}

\begin{lemma}\label{lem:cut}
Let $i\ge1$ and $t=\max\{3,\lceil c/2^i\rceil\}$.
There is a set $\widehat S_i$ of at most $56\cdot 2^{3i}$ vertices such that no cycle of order at least $t$ in $H-C-\widehat S_i$ has two disjoint paths to $C$ in $H-\widehat S_i$.
Its construction uses only flows and the cycle tests of \cref{lem:queries}.
\end{lemma}
\begin{proof}
Start with $Q=\varnothing$.
As long as possible add to $Q$ the vertices of a cycle of order at least $t$ in $H-C-Q$ containing two vertices whose joint addition raises $\rho(Q)$ by two.
Try all pairs by flows and a cycle test.
If we add $a$ cycles, the final rank $r$ is at least $2a$.
Every cycle $D$ of order at least $t$ disjoint from $C\cup Q$ satisfies $\rho(Q\cup D)\le r+1$.
Otherwise we could add two vertices of $D$ in succession with positive marginal increases, by submodularity.
Take $\widehat S_i$ as in \cref{lem:expand}.
A surviving cycle meeting $Q$ cannot even reach $C$, since $Q\subseteq L'$ in that construction.
This proves the required separation.

It remains to bound $r$.
Take $r$ disjoint paths from $C$ to $Q$, trimmed from their last vertex on $C$ to their first subsequent vertex in $Q$.
Two paths ending on the same added cycle give a detour of length at least $t/2$ between their ends on $C$, using the longer arc of that cycle.
Divide $C$ in cyclic order into at most $2^{i+1}$ intervals of at most $\lceil t/2\rceil$ consecutive vertices.
The two ends must lie in different intervals, as the distance within one interval is less than $t/2$ and $C$ is longest.

Fix two intervals $I,J$.
Each added cycle supplies at most one such pair with ends in $I,J$.
The corresponding detours are vertex-disjoint.
As the endpoints in $I$ advance in cyclic order, those in $J$ must occur in reverse order.
Indeed, if their cyclic order were $x,x',y,y'$ for detours $xy,x'y'$, deleting the two short arcs $xx'$ and $yy'$ and inserting both detours would give a longer cycle.
Now take the detours in order of their ends in $I$.
Alternately join consecutive detours along $J$ and along $I$.
The connecting intervals on each side are disjoint, so this gives a simple path.
By \cref{lem:vine} there are at most $7c/t\le7\cdot 2^i$ detours for this interval pair.

Thus at most $14\cdot 2^{3i}$ unordered pairs of the $r$ paths end on a common added cycle.
Since $q\le1+\binom q2$ for every nonnegative integer $q$,
\[
  2a\le r\le a+14\cdot 2^{3i}.
\]
It follows that $r\le28\cdot 2^{3i}$, as required.
\end{proof}

\paragraph{Nested vertex sets.}
Use the thresholds $t_i=\max\{3,\lceil c/2^i\rceil\}$ for $i=1,2,\ldots$ through the first value three.
Start with $K_0=V(H)$ and $S_0=\varnothing$.
Compute each cut in the original $H$ and put
\[
 S_i=S_{i-1}\cup(\widehat S_i\cap K_{i-1}),
 \qquad |S_i|\le64(2^{3i}-1).
\]
In $H[K_{i-1}\setminus S_i]$ let $K_i$ consist of $C\setminus S_i$ and all other vertices having two paths to distinct surviving vertices of $C$ disjoint except at the start.
These tests are flows.
Call each component $R$ of $H[K_{i-1}\setminus(S_i\cup K_i)]$ a component removed at step $i$.

Each $R$ has at most one neighbor in $K_i$, called its \emph{anchor} when present.
Otherwise take a path through $R$ between distinct such neighbors.
An internal vertex could still reach a surviving cycle vertex after the deletion of any one other vertex.
Indeed, it can reach at least one of the two neighbors along this path, and that neighbor retains a path to $C$.
The flow criterion would put the internal vertex in $K_i$.
Likewise a cycle in $K_i\setminus C$ has two disjoint paths to $C\setminus S_i$ in the graph used for this step, since no one vertex can block all connections.
This graph avoids $\widehat S_i$, so the cycle has length less than $t_i$.
In particular the last $K_i\setminus C$ induces a forest.

We will also use the components already removed.
In $H-(S_i\cup K_i)$ let $U_R$ be the component containing a current $R$.
It consists of $R$ and earlier pieces, each attached at a single vertex of $R$.
Its only possible neighbor in $K_i$ is the anchor of $R$.
Indeed, inductively each component outside the preceding $S_{i-1}\cup K_{i-1}$ has at most one neighbor in $K_{i-1}$.
It can be joined to $R$ only at that neighbor.
This proves the assertions by induction, including disjointness of $U_R$ for distinct $R$ removed in the same step.

\section{A hierarchy of connected sets}\label{sec:hierarchy}

We construct two related trees.
The first uses torsos to measure progress by circumference.
The second keeps track of connected sets in the original private graph.
The distinction is important because an added torso edge need not be an edge we can use in a run.

\subsection{Counting large torsos on a path}\label{sec:colors}

Consider a connected graph $R$ in which every path has length at most $p$.
Use the rooted decomposition of \cref{lem:split}.
For a node with 3-connected torso $H_X$, bag $X$ and incoming adhesion $D_X$, put
\[
 u_X=\max\{1,\circum(H_X-D_X)\}.
\]
We use the same letter for a node and its bag when there is no ambiguity.
At a fixed integer threshold $t\ge1$ call the node large if $u_X\ge t$.
Give a large node the color equal to the number of large nodes on its root path, including itself.

\begin{lemma}\label{lem:color}
The number of colors is at most $(2+2p/t)(2+4p/t)$.
For any one color the interiors are disjoint and anticomplete.
A path in $R$ has at most $2+2p/t$ runs in these interiors altogether.
\end{lemma}
\begin{proof}
In a 2-connected graph containing a cycle of length at least $t$, two distinct prescribed vertices can be joined by a path of length at least $t/2$.
Link them disjointly to the cycle, allowing trivial links, and take the longer arc.
For $t\le2$ any path between the prescribed vertices has length at least $t/2$.

Consider a root path in the decomposition.
It goes through a sequence of blocks.
For $t\ge3$ every block containing a large node has a cycle of length at least $t$ by lifting in \cref{lem:split}.
Except possibly in the two end blocks we can join the entry and exit cut vertices, which are distinct, gaining length at least $t/2$ per contributing block.
Use arbitrary connecting paths in the others.
The resulting path is simple since blocks along the route meet just at the intervening cut vertices.
This bounds the number of contributing blocks by $2+2p/t$, also for $t\le2$.

We count separately within one block.
Between successive separating pairs a terminal bag must pass a path from one pole of the incoming pair to a pole of the outgoing pair.
Start with either pole of the first pair.
Let $z$ be the current pole, $x$ the other one, and choose a pole $w$ of the outgoing pair outside $\{z,x\}$.
In the torso minus $x$ take a path from $z$ to $w$.
At a large node this graph is 2-connected and we can take length at least $\max\{2,t/2\}$, by the cycle argument and the existence of two internally disjoint routes.
Avoiding $x$ here explains why we measure the circumference after deleting $D_X$.
At other terminal bags connectivity suffices.

The path avoids the incoming pair edge.
If it uses the outgoing pair edge, this is its last edge.
Drop that edge and continue from its other endpoint.
Otherwise continue from $w$.
The new pole is either fresh or $z$ in a step adding no edges.
Any vertex seen earlier and present again must be an incoming pole, and the unselected one was avoided.
Thus the paths concatenate simply.
All remaining added edges lift in disjoint branches off the route.
A large node contributes at least $\max\{2,t/2\}-1\ge t/4$ edges.
Allowing for two end bags gives at most $2+4p/t$ large nodes in the block.

Finally, nodes of one color are incomparable.
Except for at most two runs at path ends, every run in their interiors must enter and leave through distinct vertices of the incoming adhesion.
This requires a pair, and allows at most one such traversal per interior.
For $t\ge3$ the side containing $X$ within its block, with the pair edge restored, contains a cycle of length at least $t$ avoiding the poles.
Indeed, the cycle in $H_X-D_X$ lifts on this side.
Use the 2-connectivity from \cref{lem:split} to replace the traversal by a path of length at least $t/2$ between the poles via that cycle.
It cannot use the pair edge.
When making these replacements one may first discard a prefix or suffix in an interior containing a path end.
All the new interiors are disjoint and avoid the rest of the path.
For $t\le2$ count the traversals directly by their lengths.
This proves the final bound.
\end{proof}

In this last argument we may also expand designated occurrences of the pair edges themselves.
It suffices that the traversals are disjoint apart from consecutive endpoints and that the path outside them avoids the interiors being used.

\subsection{Torsos and their copies}\label{sec:copies}

The root of the first tree has graph $H=G[\A]$ and the artificial value $c=k$.
Here $G[\A]$ denotes the original private graph.
At the root use the connected components of $H$ as the sets $R$, all at step $i=0$, with $U_R=R$, no anchors and $S_0=\varnothing$.
At each nonroot node $H$ is 3-connected.
Take a longest cycle $C$, put $c=|C|$, and use the components $R$ at all steps of \cref{sec:cut}.
In both cases decompose each $H[R]$ by \cref{lem:split}.
Create one child with graph $H_X$ for each 3-connected torso in that decomposition.
We refer to this tree as the \emph{tree of torsos}.
The graphs retain their original vertex names.

Every path or cycle in a child lifts into $H[R]$ with no decrease in length.
This holds simultaneously for disjoint paths and cycles in one torso.
In particular, the first children have circumference less than $k$.
At any subsequent step the child circumference $c'$ satisfies
\begin{equation}\label{eq:drop}
 c'\le 2c/3,\qquad
 c'<t_{i-1}\quad\text{if }i>1,
\end{equation}
since $R$ avoids $C$ and is contained in $K_{i-1}$.
All graphs used for \cref{lem:queries} therefore have no path of order $k$.

We now define the second tree.
A node of the tree of torsos can have several \emph{copies} in the second tree, or none.
A copy has an actual vertex set $A\subseteq\A$ and a list of outside labels containing all its possible outside neighbors.
Start with one copy at the root with $A=\A$ and labels $\base$.
Every subsequent actual set will be connected.
We maintain the following properties.
\begin{enumerate}
\item Call the vertices of $H$ in $A$ \emph{live}.
Edges of the private graph between live vertices are edges of $H$.
\item Each component of the private graph on $A$ after removing the live vertices has at most two live neighbors.
If there are two, they are adjacent in $H$.
\end{enumerate}
We call these components the \emph{attached components} of the copy.
The properties hold at the root.
They imply that listing the live vertices on any path in $A$ in order gives a path in $H$, possibly empty.

Fix a copy and a child $X$ from the decomposition of $H[R]$ at step $i$.
Let $V_X$ be its subtree interior in that decomposition.
Form $J_X$ by taking $V_X$ and adding all components of $U_R\setminus R$ attached at vertices of $V_X$.
In $H$ the only possible neighbors of $J_X$ outside it lie in
\begin{equation}\label{eq:gates}
 S_i\ \cup\ \{w_R\}\ \cup\ D_X ,
\end{equation}
where $w_R$ is the anchor and is omitted when absent.
Take the live vertices of $J_X$ together with all attached components of the current copy touching at least one of them.
Split the resulting induced private graph into connected components.
Each nonempty component becomes the actual set of one child copy of $H_X$.
See \cref{fig:copies}.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,
  live/.style={circle,inner sep=0pt,minimum size=5pt,fill=black},
  piece/.style={draw=ink,fill=white,rounded corners=3pt,minimum width=8mm,minimum height=6mm},
  region/.style={fill=ink!7,draw=ink!65,rounded corners=6pt}]
  \draw[region] (0,0) rectangle (3.9,1.38);
  \draw[region] (6.1,0) rectangle (8.94,1.38);
  \node[ink,above] at (1.95,1.41){first child copy};
  \node[ink,above] at (7.52,1.41){second child copy};
  \node[live,label=below:$u$] (u) at (.55,.80) {};
  \node[live,label=below:$v$] (v) at (3.35,.80) {};
  \node[live,label=below:$z$] (z) at (5,.80) {};
  \node[live,label=below:$w$] (w) at (8.38,.80) {};
  \node[piece] (a) at (1.95,.80){$B_1$};
  \node[piece] (b) at (7.24,.80){$B_2$};
  \node[piece] (d) at (5,1.94){$B_3$};
  \draw[thick] (u)--(a)--(v)--(z)--(b)--(w) (z)--(d);
\end{tikzpicture}
\caption{The component step, shown schematically in the actual graph.
The live vertices of $J_X$ are $u,v,w$, and $z$ is an outside label for the children.
Boxes $B_1,B_2,B_3$ denote attached components of the parent.
We include $B_2$ even though it touches $z$, and omit $B_3$ because it touches only $z$.
The shaded sets are the connected components after this choice.}
\label{fig:copies}
\end{figure}

Retain all inherited labels and append the live vertices of \eqref{eq:gates}, first those of $S_i$ and then the remaining at most three.
Use a fixed order within each part.
All the added labels belong to the parent actual set and lie outside the child.
They suffice because an attached component touching two live vertices projects to an edge.
The live vertices of the child are exactly the previously live vertices of $X\setminus D_X$ in its actual set.

To verify the second property in the child, remove its new live vertices.
Any remaining connected piece either consists of a previous attached component or projects into a single component of $H[J_X\setminus X]$.
The latter can lie in an earlier piece hanging at one vertex of $X$.
Otherwise its part in $R$ lies in a component off $X$ whose neighbors in $X$ are in a single incident adhesion, by the tree decomposition.
Earlier pieces hanging there add no neighbor.
In all cases the live neighbors form a clique of order at most two in $H_X$.
The first property follows from the torso construction.
This proves the invariants.

\subsection{Choosing a family of children}\label{sec:price}

A step in the tree of copies goes from a copy of $H$ to a copy of some $H_X$.
For this step use the integers
\[
 d=\lceil\log(c/u_X)\rceil,\qquad t=\lceil c/2^d\rceil.
\]
We have $d\ge1$, $t\le u_X$ and $0\le i\le d$ by \eqref{eq:drop}, since for $i>1$ the preceding threshold exceeds three.
Group the children by the triple consisting of $i$, $d$ and the color of $X$ at threshold $t$ within $H[R]$.
Use the same colors in different components.
Call one such group a \emph{family}.
All copies of the same child arising from the given parent copy belong to the same family.

\begin{lemma}\label{lem:step}
For a step with parameters $i,d$ put
\[
 z=6+3i,\qquad b=11+3i+d.
\]
The color uses at most $8+2d$ bits.
The number of new labels plus one is at most $2^z$.
Within a family the actual sets are disjoint and anticomplete.
Any path in the parent actual set has at most $2^b$ runs in these sets altogether.
\end{lemma}
\begin{proof}
The path bound in $H[R]$ is at most $4c$ by \cref{lem:vine}, also at the root by its definition.
The color count in \cref{lem:color} is therefore at most
$(2+8c/t)(2+16c/t)\le 2^{8+2d}$.
Encode colors starting at zero.
The label bound follows from \eqref{eq:gates} and $|S_i|\le64(2^{3i}-1)$.
Incomparability within $R$, the single attachments of earlier pieces, and disjointness of the $U_R$ give disjoint anticomplete sets $J_X$ within the family.
An attached component cannot meet both sides through its live neighbors, which form a clique.
Splitting into connected components preserves these properties and does not increase the number of runs.

For the path bound, delete the live vertices of $S_i$ from the path.
There are at most $1+|S_i|$ remaining intervals.
For each $R$ extend the live part of $U_R$ by the attached components touching that part.
The extensions are disjoint and anticomplete, and each has at most one remaining outside neighbor in the parent, its live anchor if present.
A visit in an interval must therefore contain an end of the interval.
There are at most two such portions per interval.

In one portion consider the sets coming from the $J_X$ before splitting them into components.
Apart from at most two end visits, each visit traverses the two distinct vertices of $D_X$, so each set has at most one such traversal.
Drop the at most two sets with end visits from this count, charging separately their end visits and any through traversals.
This costs at most four visits.
List the live vertices of $R$ in path order.
They form a simple path in $H[R]$, possibly empty, since an attached component can only join adjacent vertices and an earlier piece cannot join distinct vertices of $R$.
Each remaining traversal projects to a traversal between its two poles, possibly just their edge.
All projected vertices in the corresponding subtree interior belong to that traversal.
The simultaneous replacements in \cref{lem:color} thus bound their number by $8c/t$.
An empty projection permits only end visits.
In total the number of runs is at most
\[
  2(1+|S_i|)(4+8c/t)\le 2^{11+3i+d}.
\]
\end{proof}

In particular, given a starting copy and a sequence of family specifications, the destinations are disjoint and each determines the intermediate copies.
If $P$ has $r$ runs at the start, at most $r2^{\sum b}$ destinations meet $P$, by applying \cref{lem:step} to each run at each step.
All these statements apply to the root, even when its actual set is disconnected.

\begin{lemma}\label{lem:sum}
Put $L=\lceil\log k\rceil$.
On a chain of $m$ steps starting at the root we have
\[
 m\le2L,\qquad \sum d\le5L,\qquad \sum i\le3L,\qquad
 \sum z\le21L,\qquad \sum b\le36L .
\]
Each label list has order $O(k^3)$.
The two trees can be constructed within the time and query bounds of \cref{lem:summary}.
\end{lemma}
\begin{proof}
Write $c_0=k,c_1,\ldots,c_m$ for the successive values, padded by ones beyond $m$.
If $m>0$, then $c_1<k$, the subsequent values decrease by a factor of at least $3/2$, and $c_m\ge4$.
For the last inequality, an end of a longest path in a 3-connected graph has at least three neighbors on the path and thus lies on a cycle of length at least four.
This implies $m\le2L$.
For the step from depth $j$ to $j+1$, \eqref{eq:drop} gives $i\le 1+\log(c_j/c_{j+1})$.

We claim that $u_X\ge c_{j+3}$ for the child at depth $j+1$.
If the next two descendants exist, the longest cycles chosen at depths $j+1,j+2,j+3$ lift to three disjoint cycles in $H_X$.
Indeed, each lift from a child uses a subgraph avoiding the parent's chosen cycle and preserves disjointness.
At most two of the three cycles meet $D_X$.
The shortest of the three has order at least $c_{j+3}$.
If either descendant is absent the claim follows from $u_X\ge1$.
Thus $d\le1+\log(c_j/c_{j+3})$.
Summing, the logarithms telescope separately in the three residue classes.
This proves the first three bounds, and substituting in $z,b$ proves the others.
Each step contributes $O(c_j^3)$ labels since $i$ stops at the first threshold three.
The sum is $O(k^3)$ by geometric decrease.

At one torso node the sets $R$ are disjoint over all steps $i$.
By \cref{lem:split} the sum of child graph orders is at most a constant times the parent order.
Depth $O(\log k)$ therefore gives polynomial total order in $s+k$.
Copies of a single torso node have disjoint actual sets by induction, giving at most $s$ nonempty copies per node.
All constructions use connectivity, flow, and \cref{lem:queries}, including computation of $u_X$ and longest cycles.
Break all remaining ties deterministically.
\end{proof}

\section{Describing repeated visits}\label{sec:describe}

Call a copy \emph{heavy} if $P$ has at least seven runs in its actual set and \emph{light} otherwise.
These properties depend on the unknown exterior and the optimum $P$.
In this section we show how to obtain a polynomial list containing all chains on which every nonroot copy is heavy.

\begin{lemma}\label{lem:chain}
Fix the local input and the two trees.
Every chain from the root on which all nonroot copies are heavy can be described in at most $580L$ bits.
A deterministic algorithm decodes the chain using only the local input and the trees, within the time and query bounds of \cref{lem:summary}.
\end{lemma}

The main difficulty is that even a polynomial number of choices at each step of a chain of logarithmic length would be too many.
We first prove two exchange arguments, then give the description and count its bits.

\subsection{Contacts that remain available}\label{sec:exchanges}

Write $A_0\supseteq A_1\supseteq\cdots\supseteq A_m$ for the actual sets of a chain, starting with $A_0=\A$.
An \emph{incidence} at depth $q$ is an edge of $P$ with exactly one endpoint in $A_q$.
It carries the name of its outside endpoint, a label of the copy.
Also count a free path end in the set as an incidence carrying $\free$.
Each run pairs two incidences.
A nonfree name occurs at most twice.

An incidence survives as long as its inside endpoint remains in the actual set.
An incidence newly appearing in a step must use a newly added label, since the new outside endpoint was inside before the step.
An old incidence can never reappear after disappearing.
Two surviving incidences paired at a later depth were paired at every earlier depth where both existed, since restricting a path to a subset only cuts its intervals into smaller intervals.
They can cease to be paired even if both survive.

Group the labels by when they are exposed along the chain.
We will specify the groups below.
A group $F$ has a \emph{reserve} at $U=A_q$ if its names are outside $U$ and the following holds.
For every two distinct names $x,y$ in $F$ admitting a realization in $U$, some set outside $U$ unused by $P$ admits a realization strictly better than the best one in $U$.
The comparisons are those of \cref{sec:local}.
The supplies of unused vertices for different reserved groups will be disjoint.
We only use one realization per group at a time.

Let $V$ be a connected actual set farther down the chain, possibly $U$ itself.
No run in $V$ can have both contacts in one reserved group, by direct replacement.
The following two observations concern pairs of runs.

\begin{lemma}\label{lem:first}
For two distinct reserved groups $F,F'$ there is at most one run in $V$ with first contact in $F$ and second contact in $F'$.
\end{lemma}
\begin{proof}
Suppose two such runs occur in order as
\[
 x\, X\, y\ \cdots\ x'\, X'\, y',
 \qquad x,x'\in F,\quad y,y'\in F'.
\]
The four contacts are distinct by disjointness of groups and simplicity of $P$.
Connect $X$ to $X'$ by a shortest path between their vertex sets in $V$.
It meets them only at its ends.
The two prefixes up to these ends, joined by the connector, give a realization for $x,x'$.
The two suffixes and the same connector give one for $y,y'$.
Their total private order exceeds $|X|+|X'|$, since the meeting vertices are counted twice.
Here and below $|X|$ denotes the order of the run.
These two paths only bound the best orders, so intersections of the connector with other parts of $P$ do not matter.

Take the two replacement paths from the disjoint reserves.
Follow the first from $x$ to $x'$, reverse the segment of $P$ from $y$ to $x'$, and take the second from $y$ to $y'$.
This gives one strictly longer simple path, a contradiction.
\end{proof}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1.04cm,y=1cm,thick,>=stealth]
\foreach \s/\lab in {0/{Before},-1.24/{After}}{
  \node[anchor=east] at (-.28,\s){\small\lab};
  \draw (-.12,\s)--(.55,\s) (7.45,\s)--(8.12,\s);
  \draw[->] (-.12,\s)--(.30,\s);
  \draw[->] (7.45,\s)--(7.9,\s);
  \foreach \pos in {.55,2.85,5.15,7.45}{
    \fill (\pos,\s) circle (1.7pt);
  }
}
\foreach \pos/\lab in {.55/x,2.85/y,5.15/{x'},7.45/{y'}}{
  \node[above] at (\pos,0) {$\lab$};
}
\foreach \pos/\lab in {.55/x,2.85/{x'},5.15/y,7.45/{y'}}{
  \node[below] at (\pos,-1.24) {$\lab$};
}
\draw[ink,very thick] (.55,0)--node[above]{$X$}(2.85,0)
  (5.15,0)--node[above]{$X'$}(7.45,0);
\draw[->] (2.85,0)--(4.1,0);
\draw (4.1,0)--(5.15,0);
\node[above] at (4,0){$Q$};
\draw[ink,very thick] (.55,-1.24)--node[above]{\small first replacement}(2.85,-1.24)
 (5.15,-1.24)--node[above]{\small second replacement}(7.45,-1.24);
\draw[->] (2.85,-1.24)--(4.1,-1.24);
\draw (4.1,-1.24)--(5.15,-1.24);
\node[above] at (4,-1.24){$Q^{-1}$};
\end{tikzpicture}
\caption{The exchange in \cref{lem:first,lem:second}. The exterior segment $Q$ is preserved in reverse order. The two blue portions use disjoint new interiors.}
\label{fig:exchange}
\end{figure}

\begin{lemma}\label{lem:second}
Suppose two runs in $V$ have contacts $x,a$ and $x',a'$, where $x,x'$ belong to the same group $F$ reserved at $U$, and $a,a'$ lie in $U$.
Suppose both runs are directed away from their contacts in $F$ or both toward them.
Among disjoint connected candidate sets inside $U$ including $V$ and excluding $a,a'$, every candidate adjacent to both $a$ and $a'$ meets $P$.
\end{lemma}
\begin{proof}
Reverse $P$ if needed so that the runs go away from $F$.
Again all four contacts are distinct.
An unused candidate adjacent to both $a,a'$ gives a path between them with unused interior inside $U$, disjoint from $V$.
Joining it to the two runs gives a possible realization for $x,x'$ in $U$.
Its private order already exceeds the combined order of the two runs, as it includes $a,a'$.
Use the reserve to replace the $x,x'$ portion and the candidate to connect $a,a'$, reversing the intervening segment as in \cref{fig:exchange}.
The new interiors are disjoint, one outside $U$ and one inside.
The resulting path is strictly longer.
\end{proof}

\subsection{How far can we specify the chain?}\label{sec:phases}

We give the encoder access to $P$ and the target chain.
The decoder will know neither.
First send the $m$ family specifications of \cref{sec:price}.
A \emph{jump} from one known copy to a deeper level follows the intervening specifications, keeping all possible destinations.
They are disjoint and determine their individual routes from the known copy.
Given two names, discard candidates containing a present contact.
We use two possible rankings.
\begin{enumerate}
\item Rank by best realization for this type, as in \cref{lem:rank}.
\item For two distinct nonfree names, list all candidates adjacent to both in any fixed order.
\end{enumerate}
Both lists can be computed without $P$.
The second ranking is useful because of \cref{lem:second}.

Break the chain into phases.
Phase $j$ starts at depth $s_j$, with $s_0=0$.
There is a phase only when $s_j<m$.
The current group $F_j$ consists of all labels added since depth $s_{j-1}$ through depth $s_j$, with $F_0=\base$.
Write $h_j=|F_j|$ and $\bits_j=\lceil\log(1+h_j)\rceil$.
These groups are disjoint, since every new label comes from inside the preceding set.
Older groups $F_f$, $f<j$, have reserves at $A_{s_{f+1}}$ and at most seven selected incidences apiece, specified below.
Call a group present if some incidence with a name in it survives.
Let $D_j$ be the number of present older groups at depth $s_j$.
We will maintain
\begin{equation}\label{eq:small}
  D_j\le 2h_j+3 .
\end{equation}
This holds initially since there are no older groups.
Writing $r_j$ for the number of runs in $A_{s_j}$, we have
\begin{equation}\label{eq:run}
 r_j\le D_j^2+2h_j+2\le 16(h_j+1)^2.
\end{equation}
Indeed, runs with two older contacts are bounded by \cref{lem:first} and the impossibility of two contacts from the same reserved group.
All other runs use a current incidence or a free end.
At the root only the latter bound is needed.

\paragraph{The jump.}
Use as names the selected labels of older groups still on the decoder's list, all of $F_j$ and $\free$.
The list includes every present older group and may retain others.
For each $q>s_j$ let $B(s_j,q)$ be the sum of the step values $b$ from depth $s_j$ through the step entering depth $q$.
Call $q$ reachable if the target copy at $q$ occurs for some two available names in either ranking among the first
\begin{equation}\label{eq:rank}
 N_j(q)=2^{4+2\bits_j+B(s_j,q)}
\end{equation}
positions from $s_j$.
By \cref{lem:step} and \eqref{eq:run} at most $N_j(q)$ destinations meet $P$.
Thus any actual run with available names makes $q$ reachable by the first ranking.
The second ranking suffices if the target is listed and every listed candidate meets $P$.

Jump to the greatest reachable depth $q$, or set $q=s_j$ if no jump is possible.
If $q=m$, we are done.
Otherwise finish the phase by specifying one more step, to depth $s_{j+1}=q+1$.
We explain why this step can be specified and why \eqref{eq:small} continues to hold.
Write $V=A_{s_{j+1}}$ and let $F_{j+1}$ consist of the labels added in the phase, even if this step ends the chain.

\paragraph{Obtaining a reserve.}
Depth $s_{j+1}$ was unreachable from $s_j$.
For each pair of distinct labels in $F_j$ feasible in $V$, the first ranking must place a strictly better unused destination before $V$.
Otherwise $V$, which meets $P$, would rank at most the number of occupied destinations.
All these alternatives lie in $A_{s_j}\setminus V$, disjoint from the supplies of earlier phases.
This gives the reserve for $F_j$ at $V$.

Once the phase has been fixed, select from the incidences of $F_j$ surviving in $V$ the seven that survive farthest down the target chain, or all if fewer.
Break ties arbitrarily.
The decoder needs only their names, with repetitions allowed.
At any later depth where an unselected incidence of $F_j$ survives, all seven selections survive.
This choice is made after the jump and hence did not affect reachability in the phase.

\subsection{Why the last step is inexpensive}\label{sec:laststep}

Consider in $V$ the surviving selections from groups $F_g$ with $g<j$.
We call only these groups old in the following argument.
A surviving selection has no partner in $F_j$.
Such a run would have made $s_{j+1}$ reachable from $s_j$.
It also has no partner in an old group $F_{g'}$ with $g'>g$.
Indeed, that pairing would already have held at $s_{g'+1}$.
The selection from $F_g$ was then known at the start of phase $g'$ and the other name belonged to its current group.
This contradicts the unreachability of $s_{g'+1}$ in that phase.
The same group cannot supply both ends.
Thus an old partner of a surviving selection must be an \emph{unselected} incidence in a strictly earlier group, by applying the argument also to the other end if selected.

\begin{lemma}\label{lem:four}
An old group $F_f$ supplies partners for at most four surviving old selections in $V$.
\end{lemma}
\begin{proof}
At most two can be in $F_{f+1}$ by \cref{lem:first}, one per orientation.
If three or more came from groups $F_g$ with $g\ge f+2$, two runs would have the same orientation at $F_f$.
Their other contacts $a,a'$ are selected names available in phase $j$.
Both lie in $A_{s_{f+1}}$, since they first became labels after that depth.
The destinations from $s_j$ at depth $s_{j+1}$ are connected and contained in $A_{s_{f+1}}$.
Exclude destinations containing $a$ or $a'$.
By \cref{lem:second} every remaining destination adjacent to both meets $P$.
This includes $V$, so the second ranking makes $s_{j+1}$ reachable, a contradiction.
\end{proof}

Let $S$ count the surviving old selections and $T$ the number of old groups with a surviving unselected incidence.
Each of these $T$ groups contributes seven selections, and each other present old group contributes at least one.
There are at most $S-6T$ present old groups.
By \cref{lem:four} at least $S-4T$ selections are paired to $F_{j+1}$ or to free ends.
Consequently
\[
 D_{j+1}\le S-6T+1\le S-4T+1\le 2h_{j+1}+3,
\]
where the extra group is $F_j$.
This proves \eqref{eq:small} by induction.

It remains to name the step from $q$ to $q+1$.
The decoder knows the names available at $s_j$ and the labels added through the jump to $q$.
For the last step it also knows the common live part of $S_i$ in \eqref{eq:gates}.
Only the anchor and the two incoming poles can depend on which child we take, affecting at most six runs in $V$.

If $T=0$, all surviving old incidences are selected.
Since $V$ has at least seven runs, some run uses only known names.
If $T>0$, take the earliest old group with a surviving unselected incidence.
Its seven selections all survive and none can have an old partner, since such a partner would be unselected in a still earlier group.
Their partners are in $F_{j+1}$ or free.
This gives seven distinct runs and again one avoids the at most six affected runs.
Use the first ranking for that run among the children of the known copy at $q$ in the specified family.
Its rank is at most $N_j(q+1)$, since these children are a subfamily of all destinations from $s_j$.
This completes the description of a phase.

\subsection{Counting bits and decoding}

\begin{proof}[Proof of \cref{lem:chain}]
We specify the encoding precisely.
There are at most $m\le 2L$ phases.
By \cref{lem:step}, one plus the number of labels added in a phase is at most the product of the bounds $2^z$ of its steps.
Thus, summing over phase starts,
\[
 \sum_j\bits_j\le \lceil\log(1+k)\rceil +\sum z\le 23L.
\]

First send the step count $m$ in unary.
At each step send $d$ in unary using $d+1$ bits, $i$ in $d$ bits, and the color in $8+2d$ bits.
Indeed $d+1\le 2^d$.
Four more bits per step suffice to mark phase ends, whether there is an initial nonempty jump, whether there is a last single step, and which ranking the jump uses.
The phase flags can be placed at the ends of the phases.
The total is at most $1+13m+4\sum d\le47L$ bits.

The decoder keeps a list of old groups, initially empty.
After a phase with a last single step, send the seven selected names in $F_j$ by indices of $\bits_j$ bits, padding with a special absent value, and append the group.
This uses at most $161L$ bits.
At each new start, if the list has more than $2(D_j+1)$ groups, send a bitmap keeping just the present ones.
Use a flag to say whether a bitmap follows.
An absent old group cannot become present again.
Each bitmap removes more than half of its entries, so all bitmaps together cost at most twice the number of groups ever appended.
Including flags costs at most $3m\le 6L$.
No knowledge of $D_j$ is required to read the flags or bitmaps.

Let $B_j,Z_j$ be the sums of $b,z$ over the whole phase.
Each of at most two ranks fits, starting at zero, in $4+2\bits_j+B_j$ bits, by \eqref{eq:rank}.
The test of reachability used only the steps up to the proposed destination, so the choice of the phase end was independent of this padding.
Ranks cost at most
\[
  2\bigl(4\cdot2+2\cdot23+36\bigr)L=180L
\]
bits in total.
There are at most $7(2D_j+2)+h_j+1\le64(1+h_j)$ available names, counting the free symbol, by \eqref{eq:small}.
Use $6+\bits_j$ bits per jump name.
For the last step at most $2^{Z_j}$ additional names are needed, so use $7+\bits_j+Z_j$ bits per name.
The two pairs of names together cost at most
\[
  2(12+23)L + 2(14+23+21)L=186L .
\]
The five costs sum to $580L$.

Read the specifications first.
Within a phase read the jump names and rank when required, recover the route to the indicated destination by parent pointers, and then decode any final step using the now known labels.
Only after this do we read the new selections and update the list.
All lists use fixed orders.
The decoder rejects malformed instructions, missing entries and out-of-range indices.
It works only on the explicit trees, with \cref{lem:queries} for the first ranking.
No test that a description comes from an optimum is needed.
The empty chain at the root requires no phase.
\end{proof}

\section{Keeping a polynomial number of vertices}\label{sec:finish}

We next use \cref{lem:chain} to bound the bag sizes in a decomposition of a restricted private graph.
There can still be many bags.
We deal with their number in a separate step.

\subsection{Restricting the bags}

Enumerate all binary strings of length at most $580L$.
Mark the root and the copies on all successfully decoded chains.
Call a node of the tree of torsos \emph{active} if any copy of it is marked.
This includes all ancestors of active nodes.
There are $O(k^{580})$ strings, and hence $O(k^{581})$ active nodes.
Importantly, every copy of an inactive node has a light nonroot copy on its chain, possibly itself.
This follows from \cref{lem:chain}, even if some earlier copies were marked by descriptions unrelated to $P$.

Define a set $Z$ of original vertex identities as follows.
For each active nonroot node include its chosen cycle and all its cuts $S_i$.
Also include the incoming adhesion and the anchor, if any, used in creating that node.
Each node contributes $O(k^3)$ vertices, so
\begin{equation}\label{eq:Z}
 |Z|=O(k^{584}).
\end{equation}

For every nonroot torso node $Y$, take together the disjoint actual sets of all its copies.
They have a common set of possible contacts of order $O(k^3)$.
Use $\base$ and all the vertices of \eqref{eq:gates} on the fixed route to $Y$, whether live or not.
Each such vertex is outside every resulting copy.
Indeed it was either already outside at that step or excluded from the actual set by the step.
The bound follows by summing $O(c^3)$ along the route as in \cref{lem:sum}.
Apply \cref{lem:rank} with $a=6$.
Let $T(Y)$ be the union of the stored realizations.
Its order is $O(k^3(k^3)^{12})=O(k^{39})$.
For every light copy of $Y$ this set covers all uses by $P$.

For each inactive child $X$ of an active node, restrict the vertices of the bag $X$.
Keep in that bag only the incoming poles along its route and vertices in $T(Y)$ for nonroot nodes $Y$ along the route, including $X$.
This leaves $O(k^{40})$ vertices in $X$.
A vertex in $X$ that is never an incoming pole belongs to a copy at every step of the route.
Indeed the torso vertex sets are nested, the vertex starts live and it is introduced at every step, so it is carried into a unique child component every time.
If it lies on $P$, some light copy on the resulting chain puts it in one of the sets $T(Y)$.
Thus the restriction is safe.

Compute all restrictions on the original local input before deleting any vertices.
Delete a vertex globally if any restriction deletes it.
For the arbitrary exterior fixed in \cref{sec:local}, none of these deletions loses a vertex of the same optimum $P$.
This justifies simultaneous deletion even for overlapping bags.
Write $A'$ for the surviving private set and replace $Z$ by $Z\cap A'$.

\begin{lemma}\label{lem:glue}
The graph on $A'$ has a polynomial-time constructible tree decomposition with bags of order $O(k^{40})$ and adhesions of order $O(k^3)$, each containing at most three vertices outside $Z$.
\end{lemma}
\begin{proof}
Work up the active part of the tree of torsos.
At each active node we decompose its auxiliary graph on the surviving vertices, including all surviving torso edges.
Empty bags are allowed.

At a nonroot node set aside the surviving vertices on $C$ and in the final $S_i$.
The remaining final $K_i$ induces a forest, so use singleton and edge bags with adhesions of order at most one, by rooting each tree.
Join the components through an empty bag.
Reattach the components $R$ in reverse order of removal.
Each has at most its anchor as a neighbor in what has already been assembled, since the cycle and cuts are set aside.

For $H[R]$ use the decomposition of \cref{lem:split} restricted to the surviving vertices.
Every inactive 3-connected bag now has order $O(k^{40})$ by the preceding restriction.
Replace each active child bag by the recursively constructed decomposition of its surviving torso.
Each surviving incident adhesion is a clique on at most two vertices in that torso.
Consequently some bag of the replacement covers it.
Attach the neighboring piece there, using an arbitrary bag for an empty intersection.
Since each replacement uses only vertices of the replaced bag, the intersections across the old tree edges are exactly the surviving old adhesions.
The occurrences of each vertex remain connected, and the bags cover all required edges.

If the anchor survives and is not set aside, add it to every bag of this decomposition of $R$ and join to an assembled bag containing it.
Otherwise join by an arbitrary tree edge with empty intersection.
If there is any active child in $R$, the anchor belongs to $Z$ whenever it survives.
Thus adding an anchor outside $Z$ only occurs with no recursive replacements in $R$, where the adhesions had order at most two.
Finally add the surviving vertices set aside at this node to every bag of the assembled piece.
They all belong to $Z$.
At the root simply treat the connected components by the same bag replacements and join them through an empty bag.

The initial forest contributes at most one vertex per adhesion and an unreplaced decomposition contributes at most two.
The anchor rule and the additions from $Z$ give the claimed bound of three outside $Z$.
Along any route of recursive replacements, the additions to a bag or adhesion are bounded by the sum of $O(c^3)$ over the route, which is $O(k^3)$.
Reattaching an earlier component by a tree edge does not add its vertices to the bags already assembled.
This proves the size bounds.
The construction uses the polynomial-size tree of torsos and each active node is processed only once.
\end{proof}

\subsection{Reducing the number of bags}

We record a selection rule used twice.
In a rooted tree decomposition of a private subset, designate the root and a number of other bags, $p$ bags altogether.
Close them under least common ancestors and call the resulting bags selected.
There are at most $2p$ selected bags since each added node branches in the tree on selected nodes.
Each component of unselected nodes has one selected neighbor above and at most one below.
Two incomparable neighbors below would have a selected least common ancestor inside the component.
There are $O(p)$ different neighbor sets, since two neighbors form an edge of the tree connecting each selected node to its nearest selected ancestor.

For each unselected component form a group of the vertices occurring exclusively in it.
These groups are disjoint and anticomplete.
They partition the vertices outside the selected bags by connectedness of occurrences.
Each group's neighbors within the decomposed graph lie in the one or two adhesions to its selected neighbors.
Indeed an edge from the group is covered inside the component, and a vertex there that occurs elsewhere must cross an incident adhesion.

Suppose the bags have order $O(k^{40})$ and the private subset has $O(k^3)$ possible outside neighbors.
For groups with the same selected neighbors take as common labels those outside neighbors and the one or two selected bags.
Retain the first $M+1$ groups for each single type according to \cref{lem:rank}.
Every group meeting $P$ is retained.
The total number retained is
\begin{equation}\label{eq:retain}
 O\bigl(p k^2(k^{40})^2\bigr)=O(p k^{82}).
\end{equation}
This counts groups, and we still have to restrict the size of each retained group.

\summarylemma*
\begin{proof}
In the decomposition of \cref{lem:glue} designate one bag per vertex of $Z$, together with the root.
Keep all selected bags after closure.
By \eqref{eq:Z} and \eqref{eq:retain}, at most $O(k^{584+82})$ groups are retained.
Here the outside labels are $\base$.
For a single retained group $W$ we need only its own boundary, consisting of $\base$ and at most two adhesions, of total order $O(k^3)$.
The tree component restricted to $W$ gives a decomposition with adhesions of order at most three, since all vertices of $Z$ have a selected occurrence.

Apply \cref{lem:mark} within $W$ against its own boundary.
There are $O(k^9)$ marks.
In the restricted decomposition designate one bag for each mark and the root and apply the selection rule again.
Keep the selected bags, of total order $O(k^{9+40})$, and retain $O(k^{9+82})$ inner groups.

An inner group has at most six possible neighbors in $W$ outside the group, from its two incident adhesions.
Every run in it must use at least one of these six as a contact.
Otherwise it would be a whole run in $W$ avoiding all marks.
Each contact occurs at most twice, so the group has at most twelve runs.
Moreover only $O(k^3)$ types are possible, since one contact is among the six and the other is among these six, the boundary of $W$ and the free symbol.
Store best realizations within this one inner group for all lists of at most twelve such types.
They cover its use by $P$ and take
\[
 O\bigl(k(k^3)^{12}\bigr)=O(k^{37})
\]
vertices.
It follows that each retained outer group contributes at most
$O(k^{9+40}+k^{9+82+37})=O(k^{128})$ vertices.

The total order, including the outer selected bags, is
\[
 O(k^{584+40}+k^{584+82+128})=O(k^{794}).
\]
Return the graph induced on these private vertices with their original edges to $\base$.
All tests in this final stage use original edges.
The original optimum survives the first restrictions and remains optimal with the same tie rule after them.
The two selections and the final tables preserve it as well.
Since the exterior was arbitrary and deleting vertices cannot increase path order, the summary has the asserted property.

There are polynomially many strings, nodes, types, constant-length lists and candidates in $s+k$.
All computations use explicit graphs, polynomial-time operations and the tests of \cref{lem:queries}.
In particular, a large table never has to be supplied as input to one query.
This proves the claimed resource bounds.
\end{proof}

\section{From a local summary to the kernel}\label{sec:global}

\mainresult*
\begin{proof}
Compare $k$ with the graph order before doing any computation polynomial in $k$.
Answer yes at zero and no above the order.
For $k=1$ test nonemptiness.
For $k\ge2$ discard isolates and compare again, so the remaining order $n$ is polynomial in the input length even if many isolated vertices were implicit.
For $k<5$ direct enumeration suffices.
Henceforth $5\le k\le n$.

Run undirected depth-first search.
If the stack ever reaches order $k$, answer yes.
Otherwise every vertex $v$ has fewer than $k$ strict ancestors, and different child subtrees of $v$ are anticomplete.
Process vertices in postorder.
We maintain for the subtree at $v$ a summary in the sense of \cref{sec:local}, with its strict ancestors as labels, unless we have already answered yes.
Each completed summary is an induced subgraph on original vertices and has order $O(k^{794})$.

Replace the child subtrees at $v$ by their summaries, one at a time.
Each replacement preserves maximum path order in every exterior of the subtree at $v$, by applying its guarantee with all remaining vertices as exterior.
The labels common to the children are the strict ancestors of $v$ and $v$ itself, at most $k$ vertices.
We must avoid making one query on all the children.

For every single type on the common labels, including free ends, rank the children by the maximum order of a realization in the child summary.
Break ties by child index.
Find these orders separately for each child by \cref{lem:queries}, since a completed summary has no path of order $k$.
Retain the first $k+1$ feasible children for each type, or all if fewer.
In any exterior, a longest path has at most $k+1$ runs in the children altogether, since deleting the common labels separates them.
If a run uses a discarded child, at least $k+1$ retained children can serve its type with at least its order.
At most $k$ are occupied by other runs.
Substitute into an unused one without loss.
This leaves the number of runs unchanged and reduces the number using discarded children.
Repeating proves that the retained children suffice.

Assemble the retained summaries and $v$ with all their original edges.
The resulting private graph has order
\[
 s\le 1+(k+1)^3 O(k^{794})=O(k^{797}).
\]
Ask directly for a path of order $k$ in it.
A positive answer gives a path in the input graph.
On a negative answer use \cref{lem:summary} to obtain the summary at $v$, restoring the uniform order bound independently of the depth.
At the root of each component there are no outside labels.
If no query has answered yes on an assembly, the preservation property gives a negative answer for every component and hence for the input graph.

Each auxiliary query has order at most
$O((s+k)k\log(s+k))=O(k^{798}\log k)$, also bounded by $O(k^{800})$.
The same bound applies to individual child queries, since each completed summary has order $O(k^{794})$.
Number query vertices locally and encode a graph of order $N$ by the upper triangle of its adjacency matrix with self-delimiting binary order and target.
We can answer a target greater than $N$ immediately.
This encoding uses $\binom N2+O(\log(N+2))$ bits.
Original names are kept only by the host.
There are at most $n$ postorder steps, and all constructions, searches, oracle calls and query writings together take polynomial bit time in the input length.
\end{proof}


\begin{thebibliography}{9}

\bibitem{bdfh}
Hans L. Bodlaender, Rodney G. Downey, Michael R. Fellows, and Danny Hermelin.
\href{https://doi.org/10.1016/j.jcss.2009.04.001}{On problems without polynomial kernels}.
\emph{Journal of Computer and System Sciences}, 75, 423--434, 2009.

\bibitem{bl}
J.~A. Bondy and S.~C. Locke.
\href{https://doi.org/10.1016/0012-365X(81)90159-X}{Relative lengths of paths and cycles in 3-connected graphs}.
\emph{Discrete Mathematics}, 33, 111--122, 1981.

\bibitem{fs}
Lance Fortnow and Rahul Santhanam.
\href{https://doi.org/10.1016/j.jcss.2010.06.007}{Infeasibility of instance compression and succinct PCPs for NP}.
\emph{Journal of Computer and System Sciences}, 77, 91--106, 2011.

\bibitem{jansen}
Bart M.~P. Jansen.
\href{https://doi.org/10.1016/j.jcss.2016.10.008}{Turing kernelization for finding long paths and cycles in restricted graph classes}.
\emph{Journal of Computer and System Sciences}, 85, 18--37, 2017.

\bibitem{survey}
Bart M.~P. Jansen.
\href{https://doi.org/10.1016/j.cosrev.2026.101035}{Quo vadis, kernelization?}
\emph{Computer Science Review}, 62, 101035, 2026.

\bibitem{jpw}
Bart M.~P. Jansen, Marcin Pilipczuk, and Marcin Wrochna.
\href{https://doi.org/10.1007/s00453-019-00614-4}{Turing kernelization for finding long paths in graph classes excluding a topological minor}.
\emph{Algorithmica}, 81, 3936--3967, 2019.

\bibitem{karp}
Richard M. Karp.
\href{https://doi.org/10.1007/978-1-4684-2001-2_9}{Reducibility among combinatorial problems}.
In \emph{Complexity of Computer Computations}, 85--103, 1972.

\bibitem{lok}
Daniel Lokshtanov.
\href{https://sites.cs.ucsb.edu/~daniello/papers/PhdThesis_Daniel.pdf}{New Methods in Parameterized Algorithms and Complexity}.
PhD thesis, University of Bergen, 2009.
\end{thebibliography}
\end{document}